\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,fancyhdr,xcolor}
\usepackage[margin=25mm,top=24mm,bottom=24mm,headheight=15pt]{geometry}
\definecolor{ink}{HTML}{184961}
\newcommand{\ph}{\varphi}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newtheorem{lem}{Lemma}
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\begin{document}
\begin{center}
{\Large\bfseries\color{ink}Two maxima below the Fibonacci reflection interval}\\[7pt]
{\large Primitive sets with additive relations and no doublings}\\[7pt]
Atsuo Sadahiro\\[2pt]
{\small ORCID 0009-0007-0245-0426 $\cdot$ 25 December 2026}
\end{center}

\noindent\textbf{Abstract.} Consider $t+1$ distinct positive integers of greatest common divisor one, with no pair $x,2x$, whose internal sum relations determine them up to scale. Write $T_t=F_{t+1}-F_{t-6}$. For $t\ge10$ we give a computer-assisted proof that the two largest attainable maxima strictly below $T_t$ are $T_t-2F_{t-9}$ and $T_t-3F_{t-9}$. Each determines its set from order eleven onward. We use Gram determinants to restrict the two largest entries after deletion and exact enumeration for four small orders.
\section{The interval and its two constructions}
An admissible set of order $n$ consists of $n+1$ distinct positive integers with gcd one, no pair $u,2u$, and rank $n$ over $\Q$ for the rows $e_u+e_v-e_w$ with $u+v=w$. Write $F_0=0,F_1=1$ and use the Fibonacci recurrence. Put
\[
 L_t=F_{t+1}+F_{t-6},\quad T_t=F_{t+1}-F_{t-6},\quad
 B_t=T_t-2F_{t-9},\quad C_t=T_t-3F_{t-9}.
\]
The interval $[T_t,L_t]$ was studied in \cite{P5}. We extend the classification below its lower endpoint. For example, at order fourteen the two values immediately below $589$ are $579$ and $574$.

\noindent\textbf{Main theorem.} For $t\ge10$ the attainable maxima in $[C_t,T_t)$ are $C_t$ and $B_t$. Each determines its set for $t\ge11$. At order ten, 83 occurs for three sets and 84 for one.

Let $P$ adjoin the sum of the largest two elements and $Q$ the sum of the largest and third largest. Put
\[
 D_n=P^{n-6}\{1,4,5,6,7,9,13\},\qquad
 E=\{1,4,5,6,7,9,13,22,31,53\}.
\]
Compose from right to left. The two constructions are $P^{t-9}E$ for $B_t$ and $PQD_{t-2}$ for $C_t$. The first starts at 84 and 137. At order ten, appending $19,32,51,83$ to either $D_6$ or $\{1,6,7,8,9,10,13\}$ supplies the other two examples. For the second, the top three entries before applying $Q$ are $L_{t-2},L_{t-3},L_{t-4}$. Half the new sum lies strictly between the top two, since $2L_{t-4}>L_{t-3}$. Thus $Q$ is allowed, as is $P$. Each new column increases the rank by one. The maximum is $2L_{t-2}+L_{t-4}=C_t$, by the first two values and addition.

\paragraph{Predecessor problem.}
For an admissible set of order $t-1$ write $M>N$ for its two largest values. Assume $M+N\ge C_t$ and two representations of $M$. The target is to force a seed of \cite{P4}. With $s=t-1$ this means $s\ge6$, $s\equiv0,4\pmod6$ and
\[
 A_s=\{F_{s+1}\}\cup\{|F_{s+1-j}+(-1)^{j+1}F_j|:1\le j\le s\}.
\]
 In Sections 2 and 3 only the sum bound is needed. Throughout $\ph=(1+\sqrt5)/2$. The pairs $83,136$ and $574,929$ give, by addition,
\[
 C_t^2>\kappa\ph^{2t},\qquad
 \kappa=0.455\ (t\ge10),\qquad \kappa=0.4636\ (t\ge14).
\]
\newpage
\section{Every additive basis has the same index}
Let $v$ be the primitive column of values. Write $A$ for any $t-1$ independent additive rows and $S=e_M+e_N$. We regard coordinate symbols as row vectors when convenient. Write $h(G)=\det(GG^T)$ for a row family $G$. Its cost is $h(G)/\ph^{2|G|}$.

\begin{prop}
For $t\ge10$ and $M+N\ge C_t$, every choice of $A$ satisfies
\[
 |\det[S;A]|=M+N,\qquad
 \Z A=\{u\in\Z^t:u v=0\}.
\]
Here $[S;A]$ denotes stacking and $\Z A$ denotes the integral row span.
\end{prop}
\begin{proof}
The signed maximal minors of $A$ form $m v$ with $m$ a nonzero integer. Indeed the cofactor vector lies in the kernel and $v$ is primitive. Expansion along $S$ gives $|m|(M+N)$. The square remainder bound of \cite[Sec.~2]{P2}, with the path estimate below, gives cost at most $b_0=2/\ph^2$. Its support hypotheses hold by adjoining the new maximum $M+N$ and removing its column. Hence $m^2<b_0/0.455<4$. Thus $|m|=1$. Choose an integral row $w$ with $w v=1$. Expansion gives $|\det[w;A]|=1$. In the resulting integral basis the coefficient of $w$ in every annihilator is zero.
\end{proof}

\begin{cor}
In coordinates relative to any fixed $A$, the matrix of all additive rows is totally unimodular. A subfamily of the original additive rows is independent over $\Q$ exactly when it is independent over the field of two elements.
\end{cor}
\begin{proof}
Every square minor of the coordinate matrix extends, up to sign, to a full minor by adjoining the complementary identity rows. Nonzero full minors have absolute value one by the proposition. Reduction modulo two preserves the rank of every row subfamily. Returning to the original columns preserves this property since $A$ has an odd maximal minor.
\end{proof}

\paragraph{Consequence for circuits.}
Every minimally dependent family of additive rows admits a relation with all coefficients in $\{1,-1\}$. Indeed extend all but one of its members to a basis. Express the omitted row in this basis. Its coordinates vanish off the family by uniqueness and are units on the other members by minimality and the corollary. Thus a dependence found by parity can be lifted on a minimal support without introducing larger coefficients.

\paragraph{Choosing the rows.}
An independent prescribed family extends to an additive basis. For a single exchange the determinant ratio is the coefficient of the row being replaced, up to sign. Any nonzero such coefficient is a unit. In particular a new row outside the span of a fixed prefix can replace a row outside that prefix. A row already in the span needs a separate argument. Membership of a value in the set survives exchange. Statements about the remaining rows of an old basis must be proved again for the new one. The row $S$ never enters an additive exchange since $Sv>0$.
\newpage
\section{Connectivity with the sum row}
Use the overlap reductions of \cite[Sec.~2]{P2}. A color is a component for nonzero inner products. A different graph joins rows of different colors that share a column. Only components without marked rows are reduced. The original support conditions are inherited from the augmented set. In particular any $j$ long rows use at least $j+1$ columns, and any two to four original triples use at least two more labels than rows.

\paragraph{Constants and path correction.}
A long color has cost at most $R=\ph^2/\sqrt5$, and a color with a short row has cost at most $b_0$. The normalized squared factor on an overlap path of $m$ rows is $F_{m+1}^2/\ph^{2m}$. For $m\ge3$ its maximum is $25/\ph^8$, attained at four. Indeed $F_{m+1}/\ph^m$ obeys a convex recurrence with weights $\ph^{-1},\ph^{-2}$. As noted in \cite[Sec.~3]{P5}, the bound $9/\ph^6$ fails at four. The factor is always at most $4/\ph^4$ for $m\ge2$. A star extracts $s=9/\ph^6$ and leaves a persistent mark. For clarity, the covering step uses the overlap graph again at termination. Each nontrivial component contains a mark. On a shortest path to a nearest mark, the first and third rows have the same color whenever the first three are ordinary. At distance two, the two shared pairs in the middle row intersect, so the first row meets the support of the mark. Three other colors there would require all three pairs and a common fourth column, contrary to the support condition for long rows. Thus each mark covers at most three colors including its own.

The covering estimate charges at most three long colors per mark, so $K=sR^3<1$. These estimates retain the square remainder bound $b_0$ since any path costs less than $b_0$ and a nonempty terminal remainder has a short row.

\begin{lem}
For the square matrix $[S;A]$, a disconnected Gram graph implies
\[
 \frac{h([S;A])}{\ph^{2t}}\le \delta:=s b_0 R
 =\frac{18}{\sqrt5\,\ph^6}<0.448603.
\]
Under the hypotheses of Section 2 the graph is therefore connected. Every connected $k$-row subfamily containing $S$ satisfies
\[
 h_k\ge (M+N)^2\ph^{-2(t-k)}\ge C_t^2\ph^{-2(t-k)}>\kappa\ph^{2k}.
\]
\end{lem}
\begin{proof}
A path with remainder costs at most $4b_0/\ph^4=8/\ph^6<\delta$ including the remainder and any earlier star factors. A previous star precludes exhaustion by a path since marks persist. An exhaustive first path would have two short ends, whereas only $S$ is short.

\paragraph{Persistence of the sum row.}
With stars alone, $S$ cannot be a center. As a leaf it would need an ordinary center on $M,N,M-N$. A further leaf on $M,M-N$ would repeat the center since the sum exceeds $M$. Hence $S$ survives. Each new mark is long and still annihilates the remaining value vector, being the signed sum of three leaves with their central entries cancelled. No other surviving row uses a deleted column. In the row-column incidence graph a separate component away from $S$ would be square by invertibility and singular by that nonzero value vector. Hence incidence remains connected. With several colors, each must therefore meet a nontrivial overlap component.

\newpage
\paragraph{Counting terminal colors.}
With $r\ge2$ stars there are at most $3r$ colors including the short one. The bound is $s^r b_0R^{3r-1}$, at most $s^2 b_0R^5<\delta$ since $sR^3=9/(5\sqrt5)<1$ and $sR^4=9\ph^2/25<1$.
With one star, three colors would require representatives of two other colors meeting the mark on different pairs. Their shared central entry must be cancelled by a common outside column, so neither is $S$. Normalize the mark to $(1,1,1)$ by column signs, changing the evaluated coordinates accordingly. After row signs and permutation the equations are
\[
 u+v+w=0,\qquad u-v+i z=0,\qquad u-w+j z=0,\qquad i,j\in\{1,-1\}.
\]
Orthogonality gives $1+ij=0$. Addition gives $3u=0$, impossible. Thus at most two colors remain and the cost is at most $\delta$. With no reduction, incidence connectivity and the absence of overlaps give one color.

\paragraph{Extension from an arbitrary connected subfamily.}
The full cost exceeds $\kappa>\delta$. Starting from the chosen rows, append a neighbor until all rows are present. For clarity we give the multiplier argument of \cite[Sec.~2]{P2}. In a connected Gram matrix of size $n$ with a short row, each inverse diagonal is at least $p_n=F_{2n-1}/F_{2n+1}$. Indeed isolate the corresponding diagonal $a$, leaving block $D$ and contact column $v$. The inverse entry is $1/(a-v^TD^{-1}v)$. For $a\le2$ this is at least $1/2$, including the singleton case. For $a=3$ a single neighbor leaves a connected block with the short row, giving the result by $p_n=1/(3-p_{n-1})$. With two or more neighbors choose $w$ supported on two contacts with their signs. Then
\[
 v^TD^{-1}v\ge (w^Tv)^2/(w^TDw)\ge4/10\ge p_{n-1}
\]
by integrality and positive definiteness, since $n\ge3$. The determinant multiplier is the reciprocal inverse diagonal at the appended row. It is at most $1/p_n<\ph^2$ by iteration from $p_1=1/2$ above the fixed point $\ph^{-2}$. Multiplication gives the asserted bound, including equality in the first comparison for $k=t$.
\end{proof}
\newpage
\section{Which labels can represent the two largest values?}
For the rest of the argument take $t\ge14$. We write $h_k$ for the Gram determinant of a connected family of $k$ rows containing $S$. A new additive row with contact vector $w$ against the family with Gram matrix $G$ gives
\[
 h_{k+1}=3\det G-w^T\operatorname{adj}(G)w.
\]
For preliminary filters we relax the constant to $0.463$. The resulting lower bounds for $k=4,\ldots,9$ are $22,57,150,391,1022,2676$. For each contact test try nonzero vectors in $\{0,\pm1\}^k$ up to overall sign. Two new rows have joint multiplier at most the product of their individual multipliers by projection. The supplementary file \texttt{207/verify.py} implements these tests.

\paragraph{Reuse and rank.}
In a basis containing two representations of $M$, no column occurs only once. Deleting such a column and its unique row preserves the gcd by the sum or difference relation and leaves full admissible rank. When two representations of $M$ are prescribed, $M$ remains, giving $M+N<2L_{t-2}<C_t$. If a summand pair occurs elsewhere only with opposite signs together, its second use is unique. Expansion on the pair costs at most $8/\ph^6<0.463$ by \cite[Sec.~4]{P2}.

Suppose $S$ and $k-1$ prescribed additive rows use $\ell<t$ columns, the remaining rows avoid $M,N$, and the prescribed additive rows stay independent off $M,N$. Then the remaining contact vectors have rank at least two. Indeed the full additive basis restricted to these $\ell$ columns has column rank $\ell$, as its kernel on all columns has full support and dimension one. The remaining restrictions have rank at least $\ell-k+1$. The contact map on the $\ell-2$ lower positions has nullity $\ell-k-1$.

\paragraph{Existence of the difference.}
If $d=M-N$ is absent, $N$ cannot be a summand of $M$ and must have two representations. Choose two for each value. The shared summands form a two-by-two binary array since distinct representations of one value are disjoint. Four shared labels would give $2M=2N$. The remaining arrays give the following exhaustive tests. The four sum rows are independent since the Gram determinants with $S$ are positive.
\begin{center}
\begin{tabular}{lrr}
\toprule
Shared labels & $h_5$ & Possible next contacts\\
\midrule
None &64&single, $164$\\
Two in different rows and columns &54&below threshold\\
Other nonempty patterns &60&single, at most $153$\\
\bottomrule
\end{tabular}
\end{center}
\newpage
No next contact meets $S$, so additional representations are impossible. In the last line the four pairs form a forest on their labels, giving independent lower restrictions. Two contacts are necessary, yet $153^2/60<391$.

In the disjoint case remove the five rows and the two top columns. The remaining kernel has dimension three. Orthogonally project each of the four summand-pair vectors onto this kernel. Each projection is nonzero by evaluation on the positive value vector. No external Gram component can touch two distinct pairs. Otherwise follow a shortest external path from one pair to the other. The first row gives 164, and the last touches two orthogonal rows, giving multiplier at most $7/3$. Since $164(7/3)<0.463\ph^{14}$, even a longer path fails by normalized monotonicity. Consequently the four projections are mutually orthogonal, which is impossible. Here and below this separation uses the projector $I-U^T(UU^T)^{-1}U$ for the remaining row matrix $U$. Different Gram components give separate inverse blocks.

\paragraph{Overlap and additional representations.}
Take $D=N+d-M$, $X=x+y-M$ and $Y=u+v-N$. The last exists by reuse of $N$. Both $x,y$ exceed $d$. If $Y$ uses $d$, sharing its other summand with $X$ would force the remaining summand to equal $2d$. Without $d$ a shared summand gives $h_4=24$. The five possible next contact vectors avoid $S$ and give 59 or 60. None permits a further contact with the first four rows. Any additional use of a top column would touch $S$ or repeat $D$. The rank test now excludes this case since the lower restrictions consist of $d$ and two different pairs sharing one vertex.

Thus $h_4=28$ when $Y$ avoids $d$, or 31 when $Y=d+a-N$. Prefer the latter whenever available. An additional representation $F$, oriented with the result positive, has contacts $(1,1,0,-1)$ or $(1,-1,-1,0)$ in order $S,D,X,Y$. Indeed its summands avoid the earlier ones by the overlap exclusions, uniqueness of a difference and the doubling prohibition. In case 28 this gives $h_5=60$ and only single contacts of value 152. The rank test requires two and $152^2/60<391$.

In case 31 it gives $h_5=64$. Both $X,F$ need contacts by the pair expansion. Testing their two contact vectors and relative inner product $0,\pm1$ leaves only separate single contacts, mutually orthogonal, giving $h_7=405$. A further contact with the first five rows can only meet $D$ or $Y$ alone, giving 1030 or 1035 respectively, with at most one such row. These tests also exclude new top representations.
\newpage
All the contact rows in this last configuration lie in separate external components. Indeed a shortest joining path closes on an orthogonal pair and $405(7/3)<0.463\ph^{16}$. In the three-dimensional kernel after deleting the five initial rows and two top columns the two pair projections are nonzero, mutually orthogonal and orthogonal to the projections of $d,a$. Hence the latter two have singular Gram matrix. It is either the identity or $I-\alpha ww^T$ with $w=(1,-1)^T$ or $(0,1)^T$. Singularity would annihilate the projection of $d-a$ or $a$, contrary to distinct positive values. Thus the displayed top representations are exhaustive.

\section{The projection bound}
Now $U$ consists of the $t-4$ external rows on $t-2$ lower columns. They are independent and their kernel is two-dimensional. For case 28 use the three test columns $d,x+y,u+v$, and for case 31 use $d,a,x+y$. Let $T$ have the test columns, $K=UU^T$, $V=UT$ and
\[
 H=T^TT,\qquad P=H-V^TK^{-1}V.
\]
Thus $P$ is positive semidefinite and singular, with positive diagonal. Every null vector annihilates the three evaluations $(d,M,N)$ or $(d,a,M)$. Eliminating $S$ gives $H+zz^T/2$ on the three initial additive rows, using $D,Y-D,X$ in case 31. The data are
\[
\begin{array}{c|cc}
& H & z^T\\ \hline
28 &\operatorname{diag}(1,2,2)&(2,1,-1)\\
31 &\operatorname{diag}(1,1,2)&(2,-3,1).
\end{array}
\]
Eliminating the external rows next gives $h_t=\det K\,J(P)$ where $J(P)=z^T\operatorname{adj}(P)z$. This functional is monotone in the positive semidefinite order since it is $\|z\|^2$ times the determinant of compression to $z^\perp$.

A root is an external row with nonzero test vector, meaning a nonzero row of $V$. Each external Gram component contains a root. Using only the roots in the projection gives $P_0\succeq P$. With $m$ external components, $R_*=1.170821>\ph^2/\sqrt5$ and $\kappa=0.4636$ we obtain
\begin{equation}
 \kappa\ph^8<J(P)\det K/\ph^{2(t-4)}\le J(P_0) R_*^m. \label{cost}
\end{equation}
A singleton component permits $3/\ph^2$ in place of $R_*$. A component with a single root of test vector $w$ subtracts $\alpha ww^T$ from $H$. Its inverse diagonal $\alpha$ is $1/3$ for a singleton and at least $3/8$ otherwise, by restriction to an adjacent pair.
\newpage
\section{Eliminating determinant 28}
First rule out simultaneous contact $(0,0,1,-1)$ with $S,D,X,Y$. This gives $h_5=60$. Reuse of $d$ requires a separate single contact with $D$, giving $h_6=152$. The only next contact meets this sixth row alone. Thus the two root rows are orthogonal and in separate components by $152(7/3)<0.463\ph^{14}$. The projection of $d$ is orthogonal to both pair projections. Their block $2I-\alpha(1,-1)^T(1,-1)$ must be singular, forcing $M=N$.

\paragraph{Finite enumeration.}
The remaining test vectors, with sign chosen once, are
\[
\begin{array}{c|rrrrrr}
 &D&X&Y&A&B&W\\ \hline
 d&1&0&0&1&1&1\\
 x+y&0&1&0&1&0&1\\
 u+v&0&0&1&0&-1&-1
\end{array}
\]
These letters denote root types. Add roots in type order, trying all relative inner products in $\{0,\pm1\}$ with earlier roots. Keep prefixes above $\kappa\ph^{2k}$ and stop each branch when none qualifies. Every root meets the initial rows, so sorting cannot lose a realizable configuration. Require coverage of all coordinates by reuse and pair expansion, and two types by the rank test. Of 215 prefixes including the empty one, 66 remain. Four have negative $\det P_0$ and two have a null vector in the direction $(1,0,0)$ or $(-4,-1,1)$, incompatible with evaluation.

With $n$ roots, test \eqref{cost} first at $m=n-1$. Only five cases pass. Each has two $D$ roots meeting with inner product one, and $m=n-2$ fails. Three cases are $DDDXY$ with determinant 2720, forcing $P$ diagonal of rank three. The other two are $DDXB,DDYA$ of determinant 1032. For all other surviving cases $m=n$. Try both singleton statuses for every root, using the coefficient bounds above, positivity and \eqref{cost}. The surviving words are $DW,DXW,DYW,DYA,DXB,AB$. The supplementary code retains all sign and edge data.

\paragraph{The $W$ cases.}
For $DW$ and $DXW$ we have $P$ equal to $\operatorname{diag}(\ell,f,2)-\alpha ww^T$ with $w=(1,1,-1)^T$, $0<\ell\le1$, $0<f\le2$. Singularity gives the null vector $(1/\ell,1/f,-1/2)^T$, hence $N=2d/\ell+2M/f>M$. For $DYW$ write the actual $W$ row as $d+x-u$ after swaps. Orthogonality and the three-entry support leave only $d-x+y$ or $d+u-v$ for the $D$ row. These yield $N=2y$ or $M=2v$.
\newpage
\paragraph{The $DYA$ and $DDYA$ cases.}
The nonzero projection of $u+v$ is perpendicular to both remaining projections. These two are collinear with positive evaluations, so their inner product is positive. The $A$ term makes it negative.

\paragraph{The $DXB$ and $DDXB$ cases.}
Write $\delta,\xi,\beta$ for the contributions from the $D,X,B$ components. For two $D$ roots the inverse block evaluated on the all-ones vector gives $\delta\ge1/2$ by restricting to the two roots. In either case $\delta,\beta\ge1/3$. The $x+y$ projection splits off. Singularity gives
\[
 (1-\delta-\beta)(2-\beta)-\beta^2=0,\quad
 \beta=\frac{2(1-\delta)}{3-\delta},\quad
 \frac13\le\delta\le\frac35.
\]
Substitute the lower bound on $\xi$ according to the $X$ component. For a singleton and a nonsingleton respectively the upper bounds on $J$ are
\[
 \frac{5(5-\delta)^2}{3(3-\delta)},\qquad
 \frac{13(5-\delta)^2}{8(3-\delta)} .
\]
Both are convex. At both endpoints multiplying by $3R_*^2/\ph^2$ and $R_*^3$ respectively gives less than $\kappa\ph^8$.

\paragraph{The $AB$ case.}
For coefficients $\alpha,\beta$ the two identities are
\[
 4-6\alpha-6\beta+5\alpha\beta=0,\qquad J(P)=20-5(\alpha+\beta).
\]
One singleton would force the other coefficient to be $6/13$. The sum $31/39$ fails \eqref{cost} with one singleton factor. Choose one neighbor of each root. The eight-row determinant is 1066. A new row meeting two earlier rows has multiplier at most $5/2$ by projecting onto their signed sum. Since $1066(5/2)<\kappa\ph^{18}$, the components are trees, with no further multiple contacts.

Two children at one root would give inverse diagonal at least $3/7$, the other at least $3/8$. But the singularity equation reads
\[
 \frac{\alpha}{2-\alpha}+\frac{\beta}{2-\beta}=\frac12,
 \qquad \frac3{11}+\frac3{13}>\frac12.
\]
Each root thus has one child. Three children farther down would have joint multiplier at most $27(1-\ph^{-2})$ by the parent inverse diagonal bound along a shortest path from $S$. This fails since $1066\cdot27(1-\ph^{-2})<\kappa\ph^{22}$. From leaves upwards, $1/(3-\sum q_i)$ applied to at most two child diagonals below $1/2$ stays below $1/2$. At each root this gives a coefficient below $2/5$, contradicting the equation. Only case 31 remains.
\newpage
\section{Deleting the maximum at a lower threshold}
Suppose $t\ge14$ and the full list of top representations is
\[
 M=N+d=x+y,\qquad N=d+a,
\]
with the six labels distinct. Put $n=t-1$ and take a basis containing the three defining rows $D,X,Y$ in the displayed order. Their independence follows also from $h(S,D,X,Y)=31$.

\begin{prop}
Unless the set is a seed, $a>d$.
\end{prop}
\begin{proof}
If $a<d$ then $5M-3(M+N)=d-a>0$. Deleting the $M$ column gives a square matrix $B$ whose cost exceeds $9(0.4636)\ph^2/25>0.4369$. Its only short rows are the disjoint $D,X$. If incidence is disconnected, restoring $M$ and dividing by the gcd in each block gives admissible sets whose maxima have lcm $M$ by primitivity. The bound $L_j\le0.76\ph^j$ gives cost at most $0.76^4$ by Section 2.

A path of length at least three with remainder costs at most $25b_0/\ph^8$. For a first path of two rows the remainder has size at least two and cost at most $5/\ph^4$. Indeed a further path costs at most $4/\ph^4$, a star with covering at most $b_0 K$, and without reduction only short colors remain. Use $b_0^2$ for several or the connected two-row bound for one. This gives $20/\ph^8$ overall. A star before a path gives at most $s b_0$. An exhaustive path yields the seed by the signed recurrence in \cite[Sec.~2]{P3} and \cite{P4}, since $F_{n+1}/2<M$.

With stars alone the tracked rows stay distinct, since two leaves share a column and marks persist. A common color gives at most $K/\sqrt5$ by the shortest path between the short rows. Separate colors give $b_0^2 K^2$ for at least two stars or $s b_0^2 R$ for one, using incidence connectivity. All these upper bounds are below $0.4369$.

The remaining possibility is one Gram color without reductions. The shortest Gram path between the short rows costs less than $1/\sqrt5$. Every inverse diagonal on it is at least $1/\sqrt5$, by endpoint elimination from each side. A further adjacent row gives cost at most $(3-1/\sqrt5)/(\sqrt5\ph^2)<0.4369$ for a single contact, even less for multiple contacts by projection onto two rows. Thus this path exhausts $B$. 
\newpage
\paragraph{The column test.}

Order the Gram path from $D$ to $X$. The row $Y$ has position $3\le j<n$ since $D,Y$ are orthogonal. Only $D,Y$ use column $N$. For that column $w$, invertibility requires $w^T(BB^T)^{-1}w=1$. Put $k=2(n-j)+1$. The tridiagonal determinant with endpoint diagonals two, interior three and adjacent entries of modulus one is $F_{2n}$. To see this, the leading determinants up to size $n-1$ start with $1,2$ at sizes zero and one. The recurrence $f_i=3f_{i-1}-f_{i-2}$ gives $f_i=F_{2i+1}$. At the final step $2f_{n-1}-f_{n-2}=F_{2n}$. The same formulas apply to trailing blocks.

The absolute cofactors at $(1,1),(j,j),(1,j)$ are $F_{2n-1},F_{2j-1}F_k,F_k$, by splitting at the deleted indices. In the mixed cofactor the chain of off-diagonal factors from $1$ to $j$ has absolute product one. Since $w$ has just two entries of modulus one,
\[
 F_{2n-1}+F_{2j-1}F_k\pm2F_k=F_{2n}.
\]
Subtract $F_{2n-1}$ and apply the Fibonacci addition rule. Thus
\[
 F_{2j-3}F_{k-2}=F_{2j-1}F_k-F_{2n-2}=\pm2F_k.
\]
For $j=3,4$ one has $k\ge19$, $F_{k-2}/F_k<2/5$ and $F_{2j-3}\le5$. For $j\ge5$ the corresponding lower bounds are $1/3$ and $13$. Neither allows equality. Finally $a=d$ would give a doubling.

\end{proof}

\paragraph{A check on the narrowest estimate.}
The inverse-diagonal argument uses the Gram path, whose edges are nonzero inner products. It is distinct from the overlap path in the reduction of Section 3. At an interior vertex the two sides each contribute at least $\ph^{-2}$ after elimination, since their endpoint inverse starts at $1/2$ and the recurrence $x\mapsto1/(3-x)$ preserves $[\ph^{-2},1/2]$. Hence the inverse diagonal is at least
\[
 (3-2\ph^{-2})^{-1}=1/\sqrt5 .
\]
The resulting upper bound $(3-1/\sqrt5)/(\sqrt5\ph^2)$ is below $0.436068$. In the opposite direction $9(0.4636)\ph^2/25>0.4369$. Both comparisons use rational bounds on the square root.

\newpage
\section{The positive difference in case 31}
\begin{prop}
Under the predecessor hypotheses with $t\ge14$, a nonseed has $M=N+d=x+y$, $N=d+a$, and $b=a-d>0$ belongs to the set.
\end{prop}
\begin{proof}
It remains to show membership. If $d$ occurs only in $D,Y$, delete those rows and the columns $N,d$. The remaining order is $t-3$ and the gcd divides two by $M-a=2d$ and primitivity. A gcd of one gives $M\le L_{t-3}$, insufficient. Otherwise $m=M/2>C_t/4$. With $n=t-3$, $m^2/\ph^{2n}>\kappa\ph^6/16>1/\sqrt5$. By the multiple-representation lemma of \cite{P3} and the seed lemma of \cite{P4}, or by deletion of a uniquely represented maximum, the second value after division is at most $L_{t-4}$. Thus
\[
 M+N=3m+a/2\le3L_{t-3}+L_{t-4}<C_t.
\]
The comparisons start at $t=14,15$ and propagate by addition. Hence $d$ occurs externally, as does $a$ by reuse.

If $b$ is absent, no external row uses both $d,a$. The sum would repeat $Y$ and the difference is absent. On $d,a,x+y$ the root types are
\[
\begin{array}{c|rrrrrr}
 &X&A&P&Q&D&G\\ \hline
 d&0&0&0&0&1&1\\
 a&0&1&1&1&0&0\\
 x+y&1&0&1&-1&0&1
\end{array}
\]
Indeed $(i,j,k)$ maps to contacts $(0,i,k,i+j)$ on the original four rows. The signed restrictions to the four positions $d,a,x,y$ of weight at most three give this list after the determinant test. Coverage is necessary and no type covers all three coordinates.

The same sorted enumeration gives 253 prefixes and ten covered cases. In \eqref{cost}, bound the number of components by the number of roots minus the number of root edges, since these cases have at most one edge. The words $XXAD$ of determinant 1064 and $QD$ of determinants 154 and 151 fail. In all seven others the upper bound on the component count is forced. For $XXAD$ of determinant 1068, $XAAD$ of determinant 1068 or 1064, and $XAD$ of determinant 442, different types belong to different components. This would make the projection matrix diagonal of rank three.

\newpage
\paragraph{The three remaining configurations.}
In $XAD$ of determinant 424 and the two $XAAD$ of determinant 1047, a $D$ root and one $A$ root meet with inner product one. All other roots lie in separate components. The $x+y$ projection splits off, so the projections of $d,a$ are collinear with positive evaluations. Eliminate the other rows of the component containing the adjacent pair, in order $D,A$ for the retained matrix.

An extra neighbor of $D$ must be a nonroot and cannot meet roots in other components. Normalize its contact with $D$ to one. The three entries below use contact $-1,0,1$ with the adjacent $A$.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Prefix&$-1$&$0$&$1$&Required minimum\\
\midrule
$XAAD$ (both orders)&1973&2637&2417&2679\\
$XAD$&799&1071&991&1024\\
\bottomrule
\end{tabular}
\end{center}
Without an extra neighbor the retained matrix has first diagonal $p=3$ and off-diagonal one. Otherwise only 1071 survives. As in the $AB$ case, $1071(5/2)<\kappa\ph^{18}$ and $1071\cdot27(1-\ph^{-2})<\kappa\ph^{22}$ exclude cycles and three children. A second child at $D$ gives 2610, below 2679. The child inverse diagonals are strictly below $1/2$. Consequently the retained matrix has $p>5/2$, second diagonal $q>2$ and off-diagonal one, since the two sides have no alternative connection.

\paragraph{Reading the ratio.}
The contribution $\eta$ of a separate $A$ component is nonnegative. In the order $d,a$ the projected block is
\[
 L=\operatorname{diag}(1,1-\eta)-
 \begin{pmatrix}p&1\\1&q\end{pmatrix}^{-1}
 =\lambda\begin{pmatrix}1&r\\ r&r^2\end{pmatrix},\qquad
 \lambda>0,\quad r=a/d .
\]
Positive semidefiniteness implies the retained matrix dominates the identity, so when $p=3$ we have $q\ge3/2$. In both cases
\[
 \boxed{\displaystyle r=\frac{L_{12}}{L_{11}}=\frac1{(p-1)q-1}\le\frac12.}
\]
This contradicts $a>d$. Thus the difference belongs to the set.
\end{proof}
\newpage
\section{Basis changes and local tests}
For a nonseed candidate put $b=a-d$, $c=a+b$, $e=b+c$. The following checks concern prescribed relations once the labels have been shown to exist. Take $Z=d+b-a$, $A=a+b-c$, $W=b+c-e$ as rows. The collision rows identify the indicated columns before taking the Gram determinant.
\begin{center}
\begin{tabular}{lrr}
\toprule
Family including $S$& Gram determinant & Binary rank without $S$\\
\midrule
$S,D,X,Y$&31&3\\
Add $Z$, $b=x$&76&4\\
Add $Z$, distinct&81&4\\
Add $Z,A$, $c=x$ and $b$ distinct&185&5\\
Add $Z,A$, distinct&209&5\\
Add $Z,A,W$, distinct&547&6\\
\bottomrule
\end{tabular}
\end{center}
For the distinct five-row prefix, the restrictions of $D,X,Y,Z$ to the $M,N$ columns show that an additive combination avoiding $M,N$ is a combination of $D-X+Y$ and $Z$. The former equals $2d+a-x-y$. To obtain an additive triple with a nonzero coefficient of this vector, the $x,y$ entries must have equal signs. Their sum already equals $M$, so this is impossible away from $M$. A fresh column also certifies independence. Thus every distinct additional additive row avoiding $M,N$ can be prescribed at this stage. This permits testing a competing row before prescribing $A$.

\paragraph{Checks.}
The supplementary scripts reconstruct 66 covered configurations for determinant 28 and ten for determinant 31. Across all 1,052 nonempty subsets of their labeled roots, every connected prefix clears the threshold. Before imposing singularity the exact identity checked is
$\det G=\det K_0\,[2\det P_0+J(P_0)]$, with $K_0$ the Gram matrix of the roots and $G$ the full prefix Gram matrix. This tests the determinant and the ordering of the coordinates.

\paragraph{Convention for the local tests.}
Restrict an external row to the displayed labels. Try at most three entries $\pm1$ up to overall sign, excluding a full triple of one sign on positive labels. Keep zero contacts when testing restrictions. For two partial rows try all mutual products in $\{0,\pm1\}$ unless the support already determines them. Use the bordering formula of Section 4 with the minima
\[
\begin{array}{c|rrrrrr}
k&6&7&8&9&10&11\\ \hline
h_k&150&391&1024&2679&7013&18360 .
\end{array}
\]
A row touching the prescribed connected prefix can always be placed next. The supplementary scripts in directories 210 through 213 give the tests in order.
\newpage
\section{The first coincidence and competing rows}
Write $M=3d+b$, $N=2d+b$. After $S,D,X,Y,Z$ at least one remaining row $F$ uses $d$ or $a$. Otherwise remove $M,N,d,a$ and the four additive rows. On $t-4$ labels there are $t-5$ independent rows. The remaining gcd divides three since $x+y-b=3d$ and the original gcd is one. Divide by it and append the largest pair sum. This raises the rank by one and cannot create a doubling. Thus $M+N<2M\le6L_{t-4}<C_t$, starting with $552<574$ and $894<929$ and continuing by addition.

\paragraph{Suppose $b=x$.}
Then $y=3d$ and $a=d+x$. On $d,a,x,y$ the possible restrictions of $F$ are $a+x-y,d-x+y,a,a-y,d$. The first two give $x=d$ or $N=2y$. The six existing columns require another nonzero restriction $R$ by the rank test. Indeed any proper column subset has full column rank in the additive basis. Contact with the first five rows maps a restriction $(i,j,k,l)$ to
$(0,i,k+l,i+j,i-j+k)$ injectively. The complete surviving list is
\begin{center}
\begin{tabular}{cccrl}
\toprule
$F$&$R$&$F\cdot R$&$h_7$&Possible next contacts\\
\midrule
$a$&$y$&0&394&none\\
$a$&$x-y$&$-1$&393&none\\
$a$&$x-y$&0&403&$D$ or $R$ alone\\
$a-y$&$x-y$&0&400&$D$ or $R$ alone\\
$d$&$x-y$&0&398&$R$ alone\\
\bottomrule
\end{tabular}
\end{center}
Testing the 1093 signed contact vectors up to sign gives the last column. A sole contact at $D$ would require $j=-i$ and $k=-2i$ with $|i|=1$, impossible. Connectivity excludes the first two cases. In the others all remaining rows avoid the six old columns and are orthogonal to $F$. If $F$ uses $m$ new labels, these rows have rank at most $m-1$ on them. Including the six additive rows gives rank at most $6+m-1$ on $6+m<t$ columns, impossible.

\paragraph{The distinct case.}
Thus $b$ differs from $x,y$ and from $d$ by the doubling prohibition. Suppose a row $F$ using $d$ or $a$ competes with the desired relation $a+b=c$. The restriction $d-a-b$ evaluates to $-2b$. At $h_6=153$ the row is $d+x-b$ up to exchange. The only further nonzero restriction on $d,a,x,y,b$ is $x-y+b$, giving rank at most six on seven columns.
\newpage
The remaining restrictions are $d,d-b,a$, initially allowing an added $\pm(x-y)$ for the first and last. All are orthogonal to $X$. A row $R$ meeting $X$ is necessary by the two-column expansion. Up to exchange, the viable pairs have $F\cdot R=0$ and give the following determinants.
\begin{center}
\begin{tabular}{crrr}
\toprule
$F$ before optional terms&$R=x$&$R=x-b$&$R=a-x+b$\\
\midrule
$d$&426&--&--\\
$d-b$&448&402&391\\
$a$&451&391&400\\
\bottomrule
\end{tabular}
\end{center}
At 391 and 400 a single next contact gives at most 1020 and multiple contacts give at most 1000. The optional terms cannot coexist with $R=x$ by orthogonality. At 402 write $F=d-b+f$, $R=x-b-f$ with a signed fresh column. The only later nonzero restrictions on the eight columns are $x-y$ and $x-y+f$. They cannot coexist as their inner product would be two. This again violates the required column rank.

\section{Separating the three remaining cases}
In the external graph after the five-row prefix call rows meeting any of $d,a,b,x+y$ roots. The roots meeting $X$ restrict to $x$ or $y$ alone and are orthogonal to $F$. Any can serve as $R$. Apart from $F$ and these roots the possibilities are $\mathcal A$ with restriction $a+b$ and $\mathcal B$ with restriction $b$. Both are orthogonal to $R$. In fact $x-y\pm b$ would have actual product one with $R=x+\cdots$, whereas the test requires zero. The pairs below are $(F\cdot\text{row},h_8)$.
\begin{center}
\begin{tabular}{cll}
\toprule
$h_7$&$\mathcal A$&$\mathcal B$\\
\midrule
426&$(0,1066)$&$(0,1102)$\\
448&$(0,1125)$&$(0,1168)$\\
451&$(0,1128),(1,1091)$&$(0,1152),(-1,1099)$\\
\bottomrule
\end{tabular}
\end{center}
For 448 the contribution on $b$ is $-1$ against $\mathcal A$ and only one further shared column is possible, excluding product $+1$. A nonroot cannot meet both $F,R$, and meeting only $F$ gives at most 1150.

\paragraph{Separation.}
Take a shortest path from an $X$ root to another kind of root and choose that $X$ root as $R$. Its internal vertices are nonroots. There is no direct edge. Start from the other end. If that end is $F$, at least two internal vertices are needed. Otherwise add the other endpoint first. In either event $h_8\le1168$ before closing the path.
\newpage
The closing vertex meets $R$ and its predecessor and is orthogonal to $X$. The predecessor is orthogonal to both $R,X$. The projection loss on $R,X$ is $3/8$ and that on the predecessor is $1/3$. The multiplier is at most $55/24$, yet
\[
 1168(55/24)=2676+2/3<\kappa\ph^{18}.
\]
Longer paths obey the same normalized bound. For 426 and 448 the same proof separates $F$ from $\mathcal A,\mathcal B$, using $F,D$ in place of $R,X$. Here $F\cdot D=1$ and the other roots and nonroots avoid $D$.

\paragraph{Cases 426 and 451.}
Delete the five initial rows and the two top columns. Project the test vectors $d,a,b,x+y$ onto the resulting three-dimensional kernel. Write $P$ for their Gram matrix. In Section 5's calculation use the transformed rows $D,Y-D,Z+Y-2D,X$. This gives
\[
 z=(2,-3,-5,1)^T,\qquad
 \kappa\ph^{10}<J(P)R_*^m,\qquad J(P)=z^T\operatorname{adj}(P)z ,
\]
where $m$ counts the external Gram components. The first and last coordinates split off by separation. Denote their positive diagonal entries by $v,u$, respectively. The middle block is singular and both evaluation values are positive. With $\rho=a/b>1$ and $w=P_{aa}$ this block is
\[
 w\begin{pmatrix}1&1/\rho\\1/\rho&1/\rho^2\end{pmatrix},
 \qquad J(P)=uv w(5-3/\rho)^2 .
\]
In case 426 the row $F$ gives $v\le2/3$ and in case 451 it gives $w\le2/3$. Thus $vw\le2/3$ in either case. Let $k$ count components with $X$ roots and $\ell$ those containing $\mathcal A$ or $\mathcal B$. Each such component subtracts at least $1/3$ on its corresponding coordinate by using one root. Thus $u\le2-k/3$ and $0<P_{bb}\le1-\ell/3$. Here $k\ge1$, $\ell\le2$ and $m\le k+\ell+1$ since every component has a root. As $(2-k/3)R_*^k$ decreases for $1\le k\le5$, we get
\[
 J(P)R_*^m\le25(2/3)(5/3)R_*^4<52.199<57.019<\kappa\ph^{10}.
\]
This excludes both cases.
\newpage
\section{Case 448 by successive pairs of columns}
We give a separate argument using signed labels. Write $F=d-b-z$ with $z$ a signed fresh label of value $d-b$. There is no $\mathcal A$ row. Its necessary orthogonality to $F$ would require its third label to have absolute value $|d-b|$, strictly smaller than $a+b$.

Delete $M,N,d,a$ and the six rows $S,D,X,Y,Z,F$. The remaining rows are independent on the retained columns, since they vanish on the discarded ones. The kernel has dimension two and contains the retained value vector, with corresponding sign changes. Start with the pair $(u,v)=(b,z)$. The only restrictions on these two columns, up to sign, are
\[
                 u-v \quad\text{and}\quad v .
\]
Indeed coefficients $i,j$ meet $Z,F$ with products $i,-i-j$. A row using $b$ is a $\mathcal B$ root orthogonal to $F$ and belongs to a different external component from $F$. A row using $z$ alone meets $F$. Neither kind lies in a component with an $X$ root. All $X$ roots avoid $z$ by orthogonality to $F$. These component labels refer to the original external graph after the five-row prefix, even after further deletions.

\paragraph{Both types are necessary.}
For the matrix $W$ of all rows still present, the orthogonal projection $I-W^T(WW^T)^{-1}W$ splits its correction term by the original components, since the Gram matrix is block diagonal across them. The test $x+y$ evaluates to $M$ and has contacts only in the $X$ group. Its support avoids the current pair. Consequently the kernel projections of $u,v$ are orthogonal to the nonzero projection of $x+y$, by separation. Both are nonzero since both labels have nonzero signed evaluations. They are therefore collinear. Without the pair type the first coordinate would project unchanged and be perpendicular to the second. Without the single type the projected block would be
\[
 I-\alpha(1,-1)^T(1,-1).
\]
Singularity annihilates the difference direction, since the sum direction has eigenvalue one. Evaluating on the retained value vector gives $u=v$, contrary to distinct absolute values. This argument uses the difference direction. The reference to the sum direction in \cite[Sec.~7]{P5}, version 1, requires this correction.

\paragraph{The step repeats.}
The pair row must be $T=u-v-g$ for a new signed label $g$. A single row is orthogonal to $T$ because the types lie in different components. It must therefore be $U=v-g-h$ for another new signed label $h$. Both rows are unique up to sign, since the first two signed entries determine the third. Neither new column can be $x,y$. The pair and single rows cannot meet $X$, and the older labels avoid $x,y$. Moreover the $X$ roots avoid $g$ and then $h$ by orthogonality to $T,U$.
\newpage
Delete $u,v$ and $T,U$. No other surviving row used either column. The kernel dimension remains two and the signed evaluations remain nonzero with distinct absolute values. On the new pair $(g,h)$, coefficients $i,j$ have products $-i,-i-j$ with $T,U$. A simultaneous contact is impossible since $T,U$ belong to different original components. Each product has absolute value at most one. Thus the only restrictions up to sign are again the pair and single types, meeting only $T$ and only $U$, respectively. To make the induction explicit, the retained row equations on the two old and two new positions are
\[
 \begin{pmatrix}1&-1&-1&0\\0&1&-1&-1\end{pmatrix}
 \begin{pmatrix}u\\v\\g\\h\end{pmatrix}=0,\qquad
 \binom{g}{h}=\begin{pmatrix}1&-1\\-1&2\end{pmatrix}\binom{u}{v}.
\]
The old two-column block has determinant one. Every other surviving row vanishes there. Thus dropping those columns leaves all surviving inner products unchanged and restricts the kernel isomorphically. The two contact classes inherit the distinct original components of $T,U$ and stay separate from the $X$ roots. Hence each repetition consumes two columns of a finite matrix, a contradiction.

We have excluded every competing row that could reuse $d$ or $a$ after $Z$. The reuse argument now forces $c=a+b=d+2b$. With this row prescribed every remaining row avoids $M,N,d,a$. This holds in each new basis containing the prefix, since a competing row in such a basis could have been tested first.

\section{The next two sums}
After $A$ an external use of $b$ is necessary. Otherwise discard $M,N,d,a,b$ and the five additive rows of the prefix. The gcd of the retained labels divides five by $x+y=3c-5b$ and $d=c-2b$. As before,
\[
 M+N<2M\le10L_{t-5}<C_t
\]
by the comparisons $570<574$ and $920<929$.

\paragraph{If $c=x$.}
On $x,y,b$ the possible nonzero restrictions and determinants are
\[
\begin{array}{c|rrrrr}
 & b & y & x & x-y & x-y+b\\ \hline
h_7&395&451&434&474&484 .
\end{array}
\]
Either choice using $b$ precludes every further nonzero restriction at $h_8\ge1024$. Each nonzero restriction touches the prefix. The seven columns would have rank at most six, impossible.

\paragraph{If $c$ is distinct.}
The prefix has determinant 209. First suppose $x=b+c$. Prescribe $x-b-c$, giving 469. Further nonzero restrictions on $x,y,b,c$ are $y,x,x-y,x-y+c,x-y+b$. The fourth would give $y=x+c$, impossible since $x=d+3b$ and $y=2d-2b$. The last gives 1024 with maximum next single contact 2608, and multiple contacts give at most 2560. Neither reaches 2679.
\newpage
Hence the remaining rows avoid $b,c$. Discard $M,N,d,a,b,c$ and the six defining rows. The gcd divides eight by $2x-y=8b$ and $d=x-3b$. This gives $M+N<2M\le16L_{t-6}<C_t$, starting with $560<574$ and $912<929$. Therefore $b+c$ is neither $x$ nor $y$.

\paragraph{Suppose $b+c$ is absent.}
An external row meeting $X$ is required by the two-column expansion. A row using $b$ restricts up to swaps to $b,x-y+b,b+c,x-b-c$. The last two have been excluded. The second permits no contact with $X$ except an excluded coincidence. Thus take $F$ restricted to $b$ and $R$ meeting $X$. The latter restricts to $x$ after a swap and is orthogonal to $F$. The eight-row determinant is 1171.

The next test shows that $F$ is the only root using $b$. Other roots restrict to $x,y$ individually or $c$ alone. The $X$ roots are interchangeable as $R$ and orthogonal to $F$. Roots on $c$ are orthogonal to $R$ with product $0,-1$ against $F$, giving 2982 and 2859. Here a root is a row meeting a test vector among $b,c,x+y$.

\paragraph{Separation and a sign test.}
A nonroot touching both $F,R$ gives at most 2532, below 2679. A nonroot touching only $F$ gives 2990. Close a shortest external path from other roots to $R$ as in Section 11. The multiplier $55/24$ is impossible since $2990(55/24)<\kappa\ph^{20}$. Thus the $X$ roots are separated from the rest.

At most one $c$ root meets $F$ with product $-1$. Call it $C_-$. With it present every further $c$ root is orthogonal to both. No root on $c$ orthogonal to $F$ can share a component with $F$ or $C_-$. Indeed put that orthogonal root first after $F,R$ and both endpoints before closing a shortest path. The last internal vertex meets an orthogonal pair and $2982(7/3)<\kappa\ph^{20}$. If the edge $F,C_-$ has an alternative path, one internal vertex gives at most 6686, below 7013. For a longer shortest detour, its penultimate internal vertex is orthogonal to the endpoint, again giving the forbidden multiplier $7/3$. Thus the edge, if present, is a bridge.
\newpage
Delete the first six rows and columns $M,N,d,a$. The kernel has dimension two. Thus the projections of $b,c$ are collinear and have positive inner product, being nonzero with positive evaluations and perpendicular to the projection of $x+y$. Yet their inner product is zero without the bridge. With the bridge, eliminating all but its endpoints from the external Gram matrix preserves their product $-1$ as the off-diagonal entry of the Schur complement. Its inverse has positive off-diagonal entry. The projection subtracts this entry, giving a negative inner product. This contradiction forces $e=b+c=d+3b$.

Neither $c$ nor $e$ can equal $M$ or $N$, since the equalities would give $b=d$, $b=2d$ or $d=2b$. Thus $e<N$, so $d>2b$. Moreover $c+e=N+4b$ could only be $M$, giving a third representation. Also $|x-y|<2N-M=a<c<e$.

\section{The last three configurations}
Prescribe $W=b+c-e$. From the seven-row prefix of determinant 547, external rows must reuse $b$ or $c$. Otherwise remove $M,N,d,a,b,c$ and the six additive rows. Since $x+y=3e-8b$ and $d=e-3b$, the remaining gcd divides eight, contradicting $16L_{t-6}<C_t$ as above.

On $x,y,b,c,e$, using the preceding value exclusions, such a row $F$ restricts up to swaps to $b,c,b+e$ or $x-y+b$. The last option permits no required row $R$ meeting $X$. In each remaining case $R$ restricts to $x$ after a swap and is orthogonal to $F$. The next test shows that only $F$ uses either $b$ or $c$. Other nonzero restrictions are $x,y,x-y,e$. Write $E$ for a row restricted to $e$ alone. All such rows are orthogonal to $R$.

\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
$F$&$h_8$&$h_9$&Both&Only $F$&$E_0$&$E_-$\\
\midrule
$b$&1144&2861&6081&7215&7412&--\\
$c$&1222&3056&6594&7800&7802&7474\\
$b+e$&1195&2988&6437&7596&7793&--\\
\bottomrule
\end{tabular}
\end{center}
The last four columns give values or upper bounds for $h_{10}$. The first two concern nonroots meeting both $F,R$ or only $F$. The subscripts on $E$ record products zero and $-1$ with $F$. Product $+1$ is impossible.
\newpage
\paragraph{The last separation.}
Roots now meet at least one of $b,c,e,x+y$. Again $X$ roots are interchangeable as $R$. A nonroot cannot meet $F,R$ simultaneously since $6594<7013$. Start a shortest path from the other end toward $R$. If the other end is $F$, at least two internal vertices are needed. Otherwise the first extra root is an $E$ row. In either case $h_{10}\le7802$ before closing. The last internal vertex meets two orthogonal rows, a contradiction to
\[
 7802(7/3)=18204+2/3<\kappa\ph^{22}.
\]
The $X$ group is therefore separate.

With $E_-$ present, testing another $E$ row gives only contact zero against each of $F,R,E_-$ and determinant 18847. Thus $E_-$ is unique if present. No $E_0$ can connect to $F$ or $E_-$ by an external path. Take $E_0$ first after the nine-row prefix, include the other endpoint if necessary, and close on an orthogonal pair as above. An alternative path around $F,E_-$ with one internal vertex gives at most $17481<18360$. A longer shortest detour again closes on an orthogonal pair. Hence $F,E_-$ is a bridge whenever it occurs.

\begin{prop}
For $t\ge14$, if an admissible set of order $t-1$ has $M+N\ge C_t$ and two distinct representations of $M$, then it is a seed.
\end{prop}
\begin{proof}
The preceding reductions leave a nonseed only in the three cases above. Let $p=c$ in the middle case and $p=b$ otherwise. Delete the initial seven rows and the five unused columns $M,N,d,a$ and the one of $b,c$ other than $p$. The remaining matrix $U$ has $t-7$ independent rows on $t-5$ columns. Its kernel has dimension two. The projections of $p,e$ are both perpendicular to the nonzero projection of $x+y$, so their positive evaluations force positive inner product.

Set $K=UU^T$ and let $\delta=1$ for $b+e$ and zero otherwise. Since only $F$ uses $p$, that inner product is
\[
 -\delta(K^{-1})_{F,F}-\sum_{H\text{ an }E\text{ row}}(K^{-1})_{F,H}.
\]
The only possible nonzero summand is the inverse entry at the bridge. It is positive by the two-endpoint Schur complement argument. The entire expression is nonpositive, a contradiction.
\end{proof}

\newpage
\section{The four finite predecessor searches}
For $10\le t\le13$ we test the same predecessor statement directly. The input is a set of $t$ values with two representations of $M$ and $M+N\ge C_t$. We describe the enumeration in \texttt{checks/finite/audit.cpp}. Count only additive rows, excluding $S$. Column $M$ occurs at least twice by construction. A column other than $M$, including $N$, cannot be absent by full support of the one-dimensional kernel. If used once, delete it and its row. The removed value is a sum or difference of retained values, preserving the gcd. The surviving independent rows give order $t-2$ with maximum $M$. Thus $M+N<2L_{t-2}<C_t$ by \cite{P2}, starting at $70<83$ and $114<136$.

\paragraph{Starting rows and order.}
Take $S$ and the two sum rows with result $M$, with $N$ in one summand pair or in neither. The two pairs are disjoint, so these cases use five or six columns. The sum rows are independent and extend to a basis. In both cases the initial three rows are connected. The first sum row alone may be orthogonal to $S$, but its two-row determinant with $S$ is then six and passes the initial bound.

Number rows from zero. At each step choose a remaining row whose earliest nonzero contact has the least index among all remaining rows. Connectivity guarantees that such a contact exists. Those indices cannot decrease. Enumerate all supports of size three, fixing the first sign positive. Introduce new columns consecutively in order of first use, flipping their signs at first use to give positive entries. No flip changes an earlier row. Thus any valid basis has an enumerated ordering with these conventions.

\paragraph{Pruning.}
At a connected prefix of size $k<t$, Section 3 requires
\[
 h_k\ge C_t^2\ph^{-2(t-k)}.
\]
For $p=1.618033988$ and $q=1.618033989$ the implemented integer lower bound is $\lfloor C_t^2 p^{2k}/q^{2t}\rfloor+1$. At the terminal use $C_t^2$ exactly. An unused candidate already touching the prefix could be placed immediately for this test, even if another order is used for enumeration. The row can be permuted forward in any putative completion, regardless of the enumeration order. The tested subfamily is connected and contains $S$, exactly as required in Section 3. A failing candidate therefore cannot occur later. Keep orthogonal candidates for possible later use. Discard a prefix if an underused column cannot be covered, or if the total remaining requirement exceeds three entries per remaining row. These tests do not require a rank estimate on candidate restrictions.

\paragraph{Integer recursion.}
For the row matrix $A$ of a prefix put $G=AA^T$, $h=\det G$ and
\[
 D=h(I-A^TG^{-1}A),\qquad v=hA^TG^{-1}e_1 .
\]
Here $e_1$ selects $S$. They are integral by the cofactor formula. For an added row with transpose $r$, set $w=Dr$ and $h'=r^Tw$.
\newpage
The Schur complement gives the updates
\[
 D'=(h'D-ww^T)/h,\qquad v'=(h'v-wr^Tv)/h.
\]
Unused columns correspond to a diagonal block $hI$ of $D$ and zero entries of $v$. The search uses signed 128-bit products in the updates. Hadamard gives $h\le 3^{13}$, and projection bounds each entry of $D$ by $h$. Also $\|v\|^2=h\,\operatorname{adj}(G)_{11}\le 3^{26}$. These bounds suffice for the stored 64-bit entries and the update arithmetic.

\paragraph{Terminal tests.}
At a square terminal matrix, recompute the determinant by fraction-free elimination and verify $\det(A)^2=h$ and $Av=he_1$. Divide $v$ by its gcd and take absolute values to undo the signed columns. Check positivity, the order of the top two labels, signs on the initial columns, distinctness, no doubling and the actual sum cutoff. Every lower row then represents a sum after restoring signs since three nonzero signed values sum to zero. The surviving sets are compared with the seed formula, and all internal sums are checked again over $\Q$.

\begin{center}
\begin{tabular}{rrrrrl}
\toprule
$t$&$C_t$&Terminals&Passing&Sets&Predecessor\\
\midrule
10&83&3,326&0&0&---\\
11&136&5,228&4&1&$A_{10}$\\
12&219&9,268&0&0&---\\
13&355&21,460&8&1&$A_{12}$\\
\bottomrule
\end{tabular}
\end{center}
Several row orders can describe the same set. Together with Section 14 this proves the predecessor statement for every $t\ge10$.

\paragraph{Base of the induction.}
By \cite{P2}, order eight has maximum at most 35. Enumerate all nine-element subsets through 35 without a doubled pair and check gcd and rank. Reduction modulo 257 is exact since every minor of size at most eight is bounded by $3^4$ and the value vector is in the kernel. This yields 443 sets. For every extension try all pair sums larger than the current maximum and discard doubled pairs.

For orders $n\ge9$, a maximum at least $C_n$ with multiple representations must be a seed maximum. Indeed $C_9=53$ also satisfies $C_9^2>0.455\ph^{18}$, and $0.455>1/\sqrt5$. Apply the multiple-representation lemma and its exhaustive path argument in \cite[Sec.~2]{P3}, with the path correction of Section 3, followed by the seed criterion in \cite{P4}. A uniquely represented maximum can be deleted, since the unique row restores it by addition and removing its column and row preserves the required rank and gcd.
\newpage
Order nine cannot be a seed. One extension of the 443 sets gives exactly three sets at or above 53, with maxima $53,53,57$. These are $E$, $P^2QA_6$ and $P^3A_6$ respectively. At order ten a uniquely represented maximum at least 83 leaves a predecessor whose top pair reaches 83. The predecessor statement excludes multiple representations there since order nine is not a seed order. Hence a second deletion is allowed. Two extensions of the 443 sets give the six maxima with multiplicity $83,83,83,84,86,92$. Adding the seed $A_{10}$ with maximum 89 completes the base. The code compares the sets themselves.

\section{Induction and uniqueness}
For $t\ge10$ we classify the entire interval $[C_t,L_t]$ simultaneously. The part below $T_t$ is the list in Section 1. The part at or above $T_t$ is
\begin{center}
\begin{tabular}{lll}
\toprule
Index&Set&Maximum\\
\midrule
$s<t$&$P^{t-s}A_s$&$F_{t+1}+F_{t-s}$\\
$s<t$&$P^{t-s-1}QA_s$&$F_{t+1}-F_{t-s}$\\
$s=t$&$A_t$&$F_{t+1}$\\
\bottomrule
\end{tabular}
\end{center}
Here $6\le s\le t$ and $s\equiv0,4\pmod6$. By the seed formula and ordering in \cite{P4}, the three largest seed entries in descending order are $F_{s+1},F_s+1,F_s-1$. Both extensions are allowed since half either new sum lies strictly between the largest two values, using $F_{s-1}>3$. Subsequent applications of $P$ propagate the displayed offsets by addition.

\paragraph{Bounds on extensions.}
For any listed set of order $n\ge9$, including the order-nine base, every extension except $P$ on any set and $Q$ on a seed has new maximum at most $L_n+L_{n-2}$. For a nonseed its third entry from the top is at most $L_{n-2}$. For an extension just one step from a seed this entry is $F_{n-1}+1$, and after two steps it is bounded by the earlier maximum. For $E$ and the two extra order-ten sets it is 22 and 32 respectively. Sums avoiding the largest are smaller than the sum of the largest and third largest. For a seed the fourth entry is at most $F_{n-1}+1\le L_{n-2}$ by \cite{P4}, and the sum of the second and third is $2F_n\le L_n+L_{n-2}$.
\newpage
\begin{proof}[Proof of the classification in Section 1]
The preceding computation establishes the base. Let $t\ge11$ and assume the simultaneous lists at preceding orders. Use
\begin{align*}
 L_{t-1}+L_{t-3}&<C_t,\\
 C_{t-1}+L_{t-3}+L_{t-5}&<C_t,\\
 2L_{t-2}+L_{t-4}&=C_t=C_{t-1}+C_{t-2}.
\end{align*}
Each comparison follows at 11 and 12 by substitution and thereafter by addition.

If the maximum has multiple representations, the seed criterion above applies. Otherwise delete the maximum, writing $M>N$ for the largest two remaining values. Their sum is at least $C_t$.

\paragraph{First case, $M\ge C_{t-1}$.}
The predecessor is listed. The first inequality permits only $P$ or, on a seed, $Q$. The two rows of the upper list continue under $P$, and the seed generates both signs. The family starting at $E$ continues to $B_t$. The standard set with maximum $C_{t-1}$ has second largest entry $L_{t-3}+L_{t-5}$, so the second inequality excludes it. The extra order-ten sets yield only 134 under $P$, below $C_{11}=136$.

\paragraph{Second case, $M<C_{t-1}$.}
If $M$ had multiple representations, the predecessor statement would force a seed with maximum $F_t>C_{t-1}$. Thus $M$ is also deletable. We have $N>C_{t-2}$, so the new predecessor is listed and the entire lower endpoint family is excluded by strictness. For each remaining set, $P$ or a seed's $Q$ would give $M\ge C_{t-1}$. The extension bound therefore gives
\[
 C_t\le M+N\le L_{t-2}+L_{t-4}+L_{t-2}=C_t.
\]
Equality forces $N=L_{t-2}$, so the unique extremizer in \cite{P2} gives $D_{t-2}$. A sum avoiding $N$ is at most $L_{t-3}+L_{t-4}=N$. Hence the forced extension is $Q$ followed by $P$. This gives exactly the standard set with maximum $C_t$.

At the base of this second case ($t=11$), the order-nine list contains two sets at 53. Both are excluded by $N>C_9$ and only $D_9$ remains.

The two cases exhaust the possibilities. The upper offsets are distinct within each sign because the only positive Fibonacci repetition is $F_1=F_2$ and consecutive seed orders are disallowed. The two lower maxima are distinct and strictly below $T_t$. Each construction is fixed by its index and sign or by the specified lower family. The two extra sets at order ten were counted explicitly.
\end{proof}

\newpage
\section*{Guide to the supplementary checks}
\small
In the separate verification package run \texttt{bash verify.sh} with Python 3.10 or later, SymPy and GNU C++17. Keep assertions enabled. The following identifiers denote subdirectories of \texttt{checks}. Numerical comparisons use rational bounds or integer tests.
\begin{center}
\begin{tabular}{cl}
\toprule
File group & Mathematical task\\
\midrule
207 & Initial shared summands and additional representations\\
208, 209 & Root lists for determinants 28 and 31\\
210 & Coincidence at $b$ and the possible competing rows\\
211 & Contacts at 426, 448 and 451, corrected bound at 426 and 451\\
212 & Coincidences at $c,e$ and the prefix of determinant 1171\\
213 & Last three prefixes and the bridge test\\
finite & Predecessor enumeration and the order-eight base\\
\bottomrule
\end{tabular}
\end{center}

The file \texttt{bridge.py} rebuilds seven prefix matrices from signed row supports and checks the determinant bounds used to close paths. For a rational candidate $q$ with $q/\kappa>1$, write $z=q/\kappa$. Since the roots of
\[
 Z^2-(F_{2n-1}+F_{2n+1})Z+1
\]
are $\ph^{2n}$ and $\ph^{-2n}$, negativity at $z$ proves $q<\kappa\ph^{2n}$. This tests the final inequalities without a floating-point comparison.

The same file checks the transformed sum column and the adjugate identities symbolically. In case 448 the signed restrictions and the vanishing of the difference projection are checked separately. The proof that the step repeats uses the separation of components in Section 12. The computations do not constitute a formal verification of that argument.

The additional check \texttt{descent.py} verifies the two allowed contact patterns, the two-column update and example chains of lengths 1 through 20. The file \texttt{QSPACE-UNIT-U218-Checks.csv} gives predictions up to order 80. The terminal and predecessor counts are populated only for the four actual searches. The later rows test constructions and bounds, not exhaustiveness.

\paragraph{Sensitivity check.}
Use \texttt{bash verify.sh full} to rerun the relaxed search. It counts $S$ for both top columns and disables the candidate coverage test. This increases the terminal count from 39,282 to 124,654 with twelve passing matrices in each search and the same two distinct sets. The two searches share code and the same theoretical reductions.

The script \texttt{audit/bounds.py} uses the smaller root $\ph^{-2d}$ of the quadratic above with $n=d=t-k>0$ to compare the recorded thresholds with $\lceil C_t^2\ph^{-2d}\rceil$. All 46 entries agree, including four terminal squares checked directly.

\paragraph{AI assistance.}
OpenAI's ChatGPT generated most of the mathematical arguments, manuscript and checking programs under the author's direction. The checks are internal. The proof has not undergone independent review or formal verification.

\end{document}